\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{15,67,100}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Nikita Miropolskiy},
  pdftitle={Recovering all submodular minimizers from a maximal chain}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathcal F}
\newcommand{\ind}{\mathbf 1}
\title{Recovering all submodular minimizers\\from a maximal chain}
\author{\href{https://orcid.org/0009-0002-7493-5514}{Nikita Miropolskiy}}
\date{3 January 2027 \quad $\cdot$ \quad Version 1}

\begin{document}
\maketitle
\begin{abstract}
Given a maximal chain of submodular minimizers with \(k\) strict steps,
we recover all minimizers deterministically in
\(k^2/4+O(k^{5/3}(1+\log k)^{2/3})\) additional exact value queries.
Weights on subsets guide the choice between individual and group tests.
They bound both the search cost within groups and the number of triangles
formed by individual tests. A matching construction proves that \(1/4\)
is sharp for each prescribed chain, even with any fixed positive chance
of correct recovery within budget. With success probability \(s\), the
sharp constant for worst-input expected cost is \(s/4\).
Lean verifies the finite bounds and the sharp asymptotic constant
under a query cap.
\end{abstract}

\section{The problem and the sharp constant}

For a finite set \(V\), a query at \(S\subseteq V\) returns the exact
real value \(f(S)\). Assume
\[
 f(S\cap T)+f(S\cup T)\le f(S)+f(T) \qquad (S,T\subseteq V).
\]
Write \(\F\) for the family of all minimizing sets. The input supplies a chain
\[
 D_0\subsetneq D_1\subsetneq\cdots\subsetneq D_k,\qquad D_i\in\F,
\]
maximal in \(\F\). Thus every minimizer comparable by inclusion with all
\(D_i\) is already in the chain. We seek a description that decides membership in \(\F\)
for every subset. We count additional queries,
allowing unrestricted adaptivity and computation. Finding a chain is
a separate problem. The chain already supplies a minimizer.

For \(k\ge1\) set
\[
 B=1+\lceil\log_2 k\rceil,\qquad r=(Bk)^{1/3},\qquad
 U(k)=k^2/4+(3r^2+6r+8)k+1 .
\]
Set \(U(0)=1\). Let \(b=\lfloor k/2\rfloor\), \(a=k-b\) and
\(p=ab=\lfloor k^2/4\rfloor\). We use \(\log=\log_e\).

\begin{theorem}\label{thm:main}
Fix the supplied chain and \(0<s\le1\).
\begin{enumerate}
\item A deterministic algorithm recovers \(\F\) within \(U(k)\) queries.
\item Suppose a randomized algorithm returns the correct family within
\(q\) queries with probability at least \(s\) on each input. Then
\begin{equation}\label{eq:cap}
 q\ \ge\ \max\big\{s(p+1)-1,\ p-2a\sqrt{b\log(1/s)}\big\}.
\end{equation}
\item Without a cap, one input fixed independently of \(s\) and the
algorithm forces expected cost at least \(s(p+1)-1\) for every algorithm with success probability
at least \(s\) on each input. A randomized algorithm meets this success
requirement with expected cost at most \(sU(k)\) on every input.
\end{enumerate}
\end{theorem}

For fixed \(s>0\), the optimal budget in part 2 is
\((1/4+o(1))k^2\) and the optimal worst-input expected cost in part 3 is
\((s/4+o(1))k^2\). Part 2 restricts only the joint event of correctness
and completion within budget. Part 3 counts every query, including on
unsuccessful runs. Both lower bounds allow the minimum to be given in
advance. For the prefix chain of a permutation of \(k\) elements they
already hold with range contained in \(\{0,1,2\}\).

\paragraph{Comparison.}
A classical example of learning implications from tight sets is the
partial order of a polymatroid extreme point~\cite{bct}.
Peng and Wu~\cite[Proposition~21]{pw} recover a family from terminal
prefix values in \(\binom{k}{2}\) additional queries and at most
\(\lceil\log_2 k\rceil\) rounds. We halve the leading query constant using
sequential decisions within and between rows. This gives no comparable
bound on rounds. Peng and Wu~\cite[Theorem~22]{pw}
also proved the expected lower bound \(s(p+1)-1\) for the prefix chain,
using a reference table and single-entry changes. We extend that
construction to simultaneous changes indexed by matchings. This yields
the full constant \(1/4\) under a budget at every fixed positive success
probability. We give both arguments below and transfer them to each
prescribed strict chain.

\section{Blocks and implications}\label{sec:blocks}

Submodularity implies that \(\F\) is closed under intersection and union.
Indeed both terms on the left of the submodular inequality are at least
the minimum. If \(S\in\F\), then \(S\cap D_0\) and \(S\cup D_k\) are
comparable with the entire chain. Maximality gives
\(D_0\subseteq S\subseteq D_k\). For \(0\le i<k\) write
\(C_i=D_{i+1}\setminus D_i\). The minimizing set
\[
 D_i\cup(S\cap D_{i+1})
\]
lies between consecutive chain members, so equals one of them. Thus
\(S\) contains all of \(C_i\) or none of it.

Let \(W=\{0,\ldots,k-1\}\) and define
\[
 E(I)=D_0\cup\bigcup_{i\in I} C_i,\qquad g(I)=f(E(I)) \qquad(I\subseteq W).
\]
Expansion preserves intersections and unions. Consequently \(g\) is
submodular, a query to \(g\) takes one query to \(f\), and every prefix
of \(W\) minimizes \(g\). The minimizing sets of \(g\) expand to exactly
\(\F\). Below we work on \(W\). We may query \(g(\varnothing)\) once
to learn the common minimum \(m\). If \(k=0\) the family is simply
\(\{D_0\}\).

Write \(i\succeq j\) if every minimizer of \(g\) containing \(i\)
contains \(j\). This relation is reflexive and transitive. The prefix
ending at \(i\) shows that \(i\succeq j\) implies \(j\le i\). Put
\[
 X_i=\{j<i:i\succeq j\}.
\]
The intersection of all minimizers containing \(i\) is
\(\{i\}\cup X_i\). Hence \(I\subseteq W\) is minimizing exactly when
\(X_i\subseteq I\) for every \(i\in I\). Indeed such a set is a union
of these least minimizers, and the empty set also minimizes. The rows
\(X_i\), together with the supplied chain, suffice as output.

\begin{lemma}\label{lem:hit}
Given the common minimum \(m\) and the rows \(X_x\) for \(x<i\),
one further query determines whether
\(X_i\cap Y\ne\varnothing\) for any \(Y\subseteq W\).
\end{lemma}
\begin{proof}
Query the set
\[
 A(i,Y)=\{i\}\cup\{x<i:(\{x\}\cup X_x)\cap Y=\varnothing\}.
\]
Compare its value with \(m\). Every earlier label in \(A(i,Y)\) brings all its consequences by
transitivity. If \(X_i\) misses \(Y\), so does \(\{x\}\cup X_x\)
for each \(x\in X_i\). Thus \(A(i,Y)\) is minimizing. A hit \(x\)
is itself omitted from \(A(i,Y)\), so then the value exceeds \(m\).
\end{proof}

We learn rows in increasing order, so these earlier rows are available.
Call a nonempty intersection a \emph{hit}. For an integer \(H\ge0\) with
\(2^H\ge k\), a hit lets us find one element of the intersection in at
most \(H\) further queries. Bisect the group as evenly as possible, test
one half and keep a half known to have a hit. Repeat until a singleton
remains. Throughout the upper bound let \(B=H+1\), including the first
test. An empty group needs no query.

\section{Choosing the tests}\label{sec:groups}

Think of individual tests in row \(i\) as edges from \(i\) to earlier
labels. A graph with \(T\) triangles has at most \(k^2/4+3T/k\) edges, as shown below.
The difficulty is that we pay even for individual tests with negative
answers. To control all these edges we first leave a candidate set
with few true implications inside it. We then use weights to control
the number of individual tests inside \emph{every} such set, including
sets that will only become known in later rows.

Fix an integer \(L\ge1\) and put \(Q=3(L+1)\).
Give each subset \(S\subseteq W\) weight \(w(S)=1\) at the start of
the algorithm. We carry the weights from row to row.
In row \(i\) start with candidates \(C=\{0,\ldots,i-1\}\).

\paragraph{First phase.}
Test the group
\[
                 G=\{j\in C:|X_j\cap C|\ge L\}.
\]
On a hit, find one \(j\in G\cap X_i\), record \(j\) and all of
\(X_j\cap C\) as true entries of \(X_i\), remove them from \(C\) and
repeat with the new group. Transitivity justifies these inferences.
On a miss, discard \(G\) and end the phase. Each hit removes at least
\(L\) candidates, so this phase costs at most \(Bi/L+1\) queries.
The surviving candidates satisfy
\begin{equation}\label{eq:sparse}
             |X_j\cap C|<L\qquad(j\in C),
\end{equation}
since discarding candidates can only decrease the counts.

\paragraph{Second phase.}
Write \(Z=\sum_S w(S)\) and
\(\pi_{ih}=Z^{-1}\sum_{S\supseteq\{i,h\}} w(S)\).
Use the following rules until \(C\) is empty, recomputing the fractions
after every update.
\begin{enumerate}
\item If some \(h\in C\) has \(Q\pi_{ih}\le 2B\), test \(\{h\}\),
record the answer and remove \(h\). Multiply the weights of all sets
containing \(i,h\) by \(1+1/L\), for either answer.
\item Otherwise test \(C\) as one group. On a miss, discard \(C\).
On a hit, find one \(h\in C\cap X_i\), record it as true and remove
it. Halve the weights of all sets containing \(i,h\).
\end{enumerate}
These rules determine \(X_i\) exactly. Any fixed rule for breaking ties
works. All decisions use just prior replies, the supplied chain and the
parameters. The weights are positive rationals. Maintaining all
\(2^k\) weights can take exponential work. Our bound counts queries.

\section{Paying for the tests}\label{sec:graph}

Let \(P_i\) consist of the labels tested by rule 1 alone, including its
negative answers. Write \(A=\sum_i |P_i|\).
For a matrix of sets \(M_i\subseteq W\) let
\[
                 M(S)=\sum_{j\in S}|M_j\cap S|
\]
count its directed edges inside \(S\). Let \(N\) count all queries,
including searches, with the common minimum supplied.

\begin{lemma}\label{lem:potential}
For every \(S\subseteq W\),
\begin{equation}\label{eq:potential}
 N+3P(S)\le Qk+\frac{Bk^2}{2L}+2k+
                 \left(1+\frac{2B}{L}\right)A+QX(S).
\end{equation}
\end{lemma}
\begin{proof}
Use the multiplicative weights method~\cite{ahk} with potential
\(\Phi(S)=Q\log(Z/w(S))\). It is nonnegative and starts at
\(Qk\log 2\le Qk\). For an update on \((i,h)\) put
\(z=\ind_{\{i,h\in S\}}\) and \(\pi=\pi_{ih}\).
Under rule 1 the total weight grows by a factor \(1+\pi/L\), giving
\[
 \Delta\Phi(S)
 = Q\big(\log(1+\pi/L)-z\log(1+1/L)\big)
 \le 2B/L-3z.
\]
Here \(\log(1+1/L)\ge1/(L+1)\), by integrating \(1/t\).
The coefficient three matches the factor in the triangle count below.
On a hit under rule 2,
\[
 \Delta\Phi(S)
 =Q\big(\log(1-\pi/2)+z\log 2\big)
 \le -B+Qz,
\]
since \(Q\pi>2B\) and \(\log(1+x)\le x\) for \(x>-1\).
The term \(-B\) covers the whole search, with a charge of \(Q\) only
when the found pair lies in \(S\). Each such pair is a distinct true
implication, so the total charge is at most \(QX(S)\).

Sum the changes over all rows. Rule 1 itself costs \(A\) queries.
The first phases and the final misses in rule 2 cost at most
\(\sum_{i=0}^{k-1}(Bi/L+2)\le Bk^2/(2L)+2k\).
These terms give~\eqref{eq:potential}.
\end{proof}

\paragraph{Triangles.}
Orient each edge from \(i\) to \(h\in P_i\).
Every edge points down in the label order. Each undirected triangle
is counted once in \(T=\sum_i P(P_i)\), at its largest label.
By~\eqref{eq:sparse}, \(X(P_i)\le (L-1)|P_i|\).
Sum~\eqref{eq:potential} over \(S=P_i\) and divide by \(k>0\) to get
\begin{equation}\label{eq:sum}
 N+3T/k\le Qk+\frac{Bk^2}{2L}+2k+
       \left(1+\frac{2B}{L}+\frac{Q(L-1)}{k}\right)A .
\end{equation}

Let \(d_i\) be the undirected degrees. For each edge, the sum of its
endpoint degrees is at most \(k\) plus the number of common neighbors.
Summing over edges counts each triangle three times. Since
\(\sum_i d_i=2A\), expansion of \(\sum_i(d_i-k/2)^2\ge0\) gives
\[
        2kA-k^3/4\le\sum_i d_i^2\le kA+3T .
\]
Thus \(3T/k\ge A-k^2/4\). Substitute this into~\eqref{eq:sum} to cancel
the leading \(A\) on the right, then use \(A\le\binom{k}{2}\le k^2/2\) in the remaining terms.
With \(Q=3(L+1)\) we obtain
\begin{equation}\label{eq:upper}
    N\le \frac{k^2}{4}+\frac32(L+1)^2 k+\frac{3Bk^2}{2L}+2k .
\end{equation}
Take \(H=\lceil\log_2 k\rceil\) and \(L=\lceil r\rceil\) as in
Theorem~\ref{thm:main}. Since \(L+1\le r+2\) and \(Bk/L\le r^2\),
the right side is at most \(U(k)-1\). One further query learns \(m\).
This proves part 1.

\section{Many simultaneous changes to a three-valued table}\label{sec:matching}

We first work on the prefix chain of \(W\). Partition \(W=A_0\sqcup B_0\)
with \(B_0\) the first \(b\) labels and \(|A_0|=a\). Use the reference
table of Peng and Wu~\cite[Theorem~22]{pw},
\[
 x_S=|S\cap A_0|,\qquad y_S=|B_0\setminus S|,\qquad
 g_0(S)=\min\{x_S,y_S,2\}.
\]
For \(u\in A_0\) and \(v\in B_0\), put
\(T_{uv}=(B_0\setminus\{v\})\cup\{u\}\). For any matching
\(M\subseteq A_0\times B_0\) lower \(g_0(T_{uv})=1\) to zero for
every \((u,v)\in M\), leaving other values unchanged. Denote the
result by \(g_M\). Every prefix minimizes every such table. The family
of minimizers identifies \(M\) by membership of the sets \(T_{uv}\).

\begin{lemma}\label{lem:submod}
Each \(g_M\) is submodular.
\end{lemma}
\begin{proof}
For \(I=S\cap U\) and \(J=S\cup U\) we must show
\(g_M(I)+g_M(J)\le g_M(S)+g_M(U)\).
Both counts \(x,y\) are modular, with \(x\) increasing and \(y\)
decreasing. For \(g_0\), choose a term attaining the minimum at each
of \(S,U\). If these terms coincide, modularity suffices. If they
differ, a term \(x\) bounds \(g_0(I)\), a term \(y\) bounds \(g_0(J)\),
and a constant term \(2\) can be used at either end. This also proves
the desired inequality when neither \(S\) nor \(U\) was lowered.

Suppose just \(S\) was lowered and abbreviate \(g=g_M\). Then
\(x_S=y_S=1\), \(g(I)\le x_I\le1\) and \(g(J)\le y_J\le1\).
Moreover \(g(I)<y_I\). Equality would give \(x_I=y_I=1\), forcing
\(I=S\) by inclusion, whereas \(g(S)=0\). Similarly \(g(J)<x_J\).
Using integrality,
\[
 g(I)+g(J)\le\min\{2,x_I+x_J-1,y_I+y_J-1\}=g(U).
\]
Finally if \(S,U\) are distinct lowered sets, the matching has distinct
endpoints on both sides. Thus \(I\subseteq B_0\subseteq J\), giving
zero on the left. Equal sets give equality.
\end{proof}

\subsection{Correct recovery within a budget}\label{sec:budget}

Each query with a varying reply tests one edge. Record a positive bit
when a query at \(T_{uv}\) returns zero, meaning \((u,v)\in M\).
Fix the random seed and truncate after \(q\) original queries.
Delete tests with fixed replies and repetitions of earlier tests
from each path. A repeated reply can be reconstructed from the path
so far. Two distinct leaves must still differ at the test where
their paths first diverge. Hence padding the shortened records by
negative bits to length \(q\) keeps all leaves distinct.

A record can decode at most one matching correctly. If every matching
in a family has at most \(t\) edges, every record on this family has
at most \(t\) positive bits. Thus for each seed at most \(\sum_{j=0}^t\binom qj\)
members of the family are decoded correctly by the deadline.
Taking expectations gives the same upper bound on the sum of
these success probabilities over the family. This uses just a finite
sum of indicators and counts no run that first succeeds after query \(q\).

The empty matching and the \(p\) single edges give \(s(p+1)\le q+1\).
For all matchings of size exactly \(t\), choose the two endpoint sets
and a bijection to get
\begin{equation}\label{eq:count}
 s\binom at\binom bt t!\le\sum_{j=0}^t\binom qj\le\binom{q+t}{t}.
\end{equation}
For the last inequality, extend each \(j\)-subset of the first \(q\)
positions by the first \(t-j\) positions of a disjoint \(t\)-set.

Multiply~\eqref{eq:count} by \(t!\) for \(1\le t\le b\).
Pair the falling products on the left in opposite orders. For \(0\le i<t\),
\[
  (a-i)(b+1-t+i)=a(b+1-t)+i(a-b+t-1-i)\ge a(b+1-t).
\]
Each factor in the falling product on the right is at most \(q+t\).
Hence \(s[a(b+1-t)]^t\le(q+t)^t\).
Write \(h=\log(1/s)\) and \(x=\sqrt{bh}\). Since
\(s^{1/t}=\exp(-h/t)\ge1-h/t\),
\begin{equation}\label{eq:root}
             q+t\ge a(b+1-t)(1-h/t).
\end{equation}

We show \(q\ge p-2ax\). This is immediate when \(b\le2x\), since then
\(p-2ax\le0\).
If \(b>2x\) and \(x<1\), the single-edge bound gives
\(p-q\le(p+1)(1-s)\le(p+1)h\le2ax^2\le2ax\).

In the remaining case \(b>2x\ge2\), let
\(j=\lfloor x\rfloor\) and \(t=j+1\le b\).
Then \(j\ge1\), \(a\ge b\ge2j+1\), \(ah\ge j^2\) and
\(0<t-x\le1\). By~\eqref{eq:root},
\[
\begin{aligned}
 t(q-p+2ax)
 &\ge a\big[t-(t-x)^2\big]+ajh-t^2\\
 &\ge (2j+1)j+j^3-(j+1)^2=(j-1)(j+1)^2\ge0 .
\end{aligned}
\]
This proves~\eqref{eq:cap} for the prefix chain. The loss from \(p\)
is \(O_s(k^{3/2})\) for fixed \(s>0\), and zero for \(s=1\).

\subsection{Expected cost}\label{sec:expected}

Consider the reference table and its \(p\) single-edge alternatives.
For fixed coins, every alternative whose changed entry is unqueried on
the reference path produces the very same replies and output. At most
one table among those alternatives and the reference table itself can
be decoded correctly. Each further correct answer requires a distinct
query on the reference path. Taking expectations, the number of
queries on the reference table has mean at least \(s(p+1)-1\).
This is the single-change argument of~\cite[Theorem~22]{pw}.

Conversely, with probability \(s\) run the deterministic algorithm and
otherwise return any answer immediately. This gives success at least
\(s\) on every input and expected cost at most \(sU(k)\).
The same upper strategy works on every supplied chain.

\section{A lower bound for each prescribed chain}\label{sec:embedding}

Fix the actual sets \(D_0,\ldots,D_k\) supplied to the algorithm.
To turn any prefix-chain instance \(g\) into an instance on this
chain, choose a representative \(v_i\in C_i\) for each block. Define
\[
 R(S)=\{i:v_i\in S\},\qquad
 F(S)=g(R(S))+\bigl|S\mathbin{\triangle}E(R(S))\bigr|.
\]
Each exact query to \(F\) can be answered with one query to \(g\).
In particular, asking about a set that splits a block only adds a
known Hamming distance to the reply.

Both \(R\) and \(E\) preserve intersections and unions. The Hamming
distance between two sets is submodular as a function of the pair,
with intersection and union taken in each coordinate. Indeed the
discrepancy between bits \(a,b\) is \(a+b-2ab\). The product is
supermodular, since it indicates that both bits are present.
Summing over the labels proves the assertion. It follows that \(F\)
is submodular.

Since \(R(E(I))=I\), we have \(F(E(I))=g(I)\). Each set \(S\) different
from \(E(R(S))\) has a strictly larger value than this expansion.
Thus the minimizers of \(F\) are exactly the expansions of minimizers
of \(g\). All the \(D_i\) minimize \(F\). Any set of indices comparable
with all prefixes is itself a prefix, as seen by taking its largest
element when it is nonempty. More explicitly, if that element is
\(j>0\), comparability forces inclusion of the prefix through \(j-1\).
An empty set or a set with largest index zero is already a prefix. Hence the prescribed
chain is maximal for \(F\).

After simulating a solver for \(F\), test membership of expansions to
decode the family for \(g\). If the solver accepts any set that is
not an expansion, report the empty family instead. This last case is
wrong for both problems, and in every other case correctness is
equivalent. The simulation preserves cost and the success event for
each seed. It transfers both lower bounds, including the fixed input
for expected cost. The Hamming distance term can enlarge the range of
the embedded oracle. The common minimum remains zero on all embedded
hard instances. This completes the proof of Theorem~\ref{thm:main}.

\section{Code and formal verification}

Lean 4.37.1 verifies the finite bounds in
\texttt{ChainRecovery.recovery}. The theorem \texttt{quarter} records
the sharp asymptotic constant under a budget. A deterministic query
tree is fixed for each supplied chain before the table is specified.
Random seeds index deterministic trees. Each tree terminates on every
execution. The budget theorem imposes no common length bound outside
the event of success by the deadline. The lower bounds allow any output
type with a decoder.

Expectation preserves constants and finite sums and is monotone on
integrable observables. The budget theorem needs only integrability
of the joint success indicators. For the expected-cost lower bound,
Lean assumes integrability of the success indicators and counts on
every admissible input of minimum zero. In the argument of
Section~\ref{sec:expected}, the only cost whose expectation we need is
that on the reference table. If its expectation is infinite, the
lower bound holds immediately.

In the formal algorithm, classical choice fixes a balanced split of
each group and a qualifying label whenever rule~1 applies. The proofs
require no particular tie order. The algorithm returns the row matrix.
Its decoder checks that
the proposed set is an expansion and that its projection is closed
under the recovered implications. The graph of individual tests occurs
only in the proof of the cost bound. In particular, the algorithm need
not know a future row to choose its current test. All declarations
below are in \texttt{ChainRecovery}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Lean declaration\\
\midrule
Group test and search & \texttt{Legal.group\_iff}, \texttt{group\_search}\\
Pruning candidates & \texttt{Plan.prune\_tree}\\
Potential changes & \texttt{Plan.rare\_step}, \texttt{Plan.frequent\_step}\\
Simultaneous cost bound & \texttt{Plan.prefix\_tree}, \texttt{Plan.cost\_bound}\\
Degree and triangle inequality & \texttt{edge\_bound}\\
Bound~\eqref{eq:upper} and extra query & \texttt{upper\_blocks\_known}, \texttt{upper\_blocks\_explicit}\\
Tuned upper bound & \texttt{scale\_cube}, \texttt{upper\_blocks\_polynomial}\\
Submodularity of matching tables & \texttt{Hard.score\_submod}\\
Counting records & \texttt{Hard.finite\_count}, \texttt{Hard.finite\_lower}\\
Pairing factors & \texttt{Hard.paired\_factors}, \texttt{Hard.finite\_power}\\
Prefix bounds & \texttt{lower\_one}, \texttt{lower\_explicit}\\
Bounds~\eqref{eq:cap} on every chain & \texttt{lower\_blocks\_one}, \texttt{lower\_blocks\_explicit}\\
Expected cost & \texttt{expected\_lower\_blocks}, \texttt{expected\_upper\_blocks\_explicit}\\
\bottomrule
\end{tabular}
\end{center}

From the topic directory run \texttt{make check} to build the proofs
with the pinned Mathlib revision and inspect the axioms.
Run \texttt{make replay} for the independent finite examples.
The proofs use no external minimization or graph bounds and assume
no computational test results.

\noindent\href{https://github.com/nikat/ai-math-results/tree/c3cc1aac663832e9f176c4f7f96452f3e4dfd30d/results/submodular-minimization}{Source and verification scripts for this edition.}

\paragraph{Contributions.}
OpenAI ChatGPT and Codex did most of the research work under the
direction of Nikita Miropolskiy. They developed the pruning and weighting
algorithm, the triangle bound, the matching lower bounds and the
prescribed-chain reduction, and wrote the Lean proofs, finite checks
and manuscript.

\end{document}